\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\newtheorem*{mainthm}{Theorem}
\kiwititle{Brownian occupation from angles}{Recovering planar Brownian occupation from angles alone}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
The distribution of the angle of a planar Brownian motion under unit-time occupation determines its full spatial occupation measure almost surely. It therefore determines the compact trace and the terminal point. This disproves a conjecture of Pemantle, Peres, Pitman and Yor. We recover the angular measures weighted by successive even powers of the radius from mixed spatial quadratic variations and reconstruct the planar measure by compact moment determinacy.
\end{abstract}
\maketitle

\section*{Introduction}
An observer at the origin records how long a Brownian particle
spends in each sector. Times of visits, distances and the order in
which the sectors are visited are all discarded. Yet the small-scale
oscillations of this angular record contain information about
distance. A spatial covariation recovers a factor of the squared
radius, and we can repeat the operation.

Pemantle, Peres, Pitman and Yor~\cite[Theorem 1.2]{PPPY} recover the
trace and endpoint from angular occupation in dimensions at least three.
Their subsequent remark discusses how full planar occupation determines
the endpoint. In the plane, Conjecture~1.3 asserts that no map recovers
the trace from angles alone. They also conjecture that one cannot
recover even the terminal angle.

\begin{mainthm} Let \(W\) be standard planar Brownian motion from zero, observed for unit time. Let
\[
 \mathcal O(E)=\int_0^1{\bf1}_{\{W_t\in E\}}\,dt,\qquad
 \mu_0(A)=\int_0^1{\bf1}_{\{\arg W_t\in A\}}\,dt
\]
be its planar and angular occupation measures. There is a Borel map of angular probability measures to planar probability measures whose value at \(\mu_0\) is almost surely \(\mathcal O\). In particular its compact trace is recoverable, and so is its terminal point \(W_1\) (hence its terminal angle).
\end{mainthm}

Thus both conjectured failures of recovery are false. The theorem
does not reconstruct the order of visits.

The text pushed to the \texttt{dot-research} branch of GitHub on
18 December 2026~\cite{First} gives the proof below through recovery
of the trace, then invokes the cut-point argument of Pemantle et
al.~\cite[Section 5]{PPPY} for the endpoint. The
\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/3337e9de643a24cc66847b7cbe7a041621b3daa0/formalization/S0005-SCOPE.md}{wedge argument}
at the end of Section~3 reached \texttt{main} with its Lean proof on
24 December.

A draft dated 21 December~\cite{HP} offers a candidate proof of recovery
of occupation, trace and endpoint from labelled half-plane times alone.
Liu~\cite[Theorem 1.1 and Proposition 2.1]{Liu} (22 December) recovers the spatial
occupation measure locally in cones in every dimension $d\ge2$,
simultaneously for all bounded time intervals and with a convergence rate.
Two further results appeared on 29 December. Wang~\cite[Theorem 1.1]{Wang} gives
one recovery map for all times in every dimension $d\ge2$ and also
treats scalar observations of Itô processes. Zhao and Zhao~\cite[Theorem 1.1]{ZZ}
give a Fourier proof in the plane for all times in version~2 of their
preprint. The November version did not address recovery.
The results of Liu and Wang each imply our theorem. At time one, Zhao and Zhao also give recovery of $\mathcal O$ and the trace. All four works
address Conjecture~1.3.

For the spatial quadratic variation of Brownian local time see
Bouleau and Yor~\cite{BY} and Perkins~\cite{Perkins}.
Pemantle et al.~\cite{PPPY} credit Bass and Khoshnevisan~\cite[Theorem 2.9]{BK}
for continuity of unweighted angular local time.
Kaspi and Rosen~\cite[Theorem 1]{KR} obtained a quadratic variation
with factor four on moving lines. Lines rotating around zero give a
local time weighted by inverse radius. Here we start with unweighted
angular occupation. A periodic Green kernel gives a mixed variation
that we iterate to obtain all even radial moments. Equation~(6)
corresponds to Wang's equation~(1.3) with doubled indices.
We use convergence in probability at time one, whereas Wang obtains
almost sure convergence uniformly on compact time intervals.

\section{Angular data and a Green-kernel formula}

Use angles in \(\mathbb T=\mathbb R/(L\mathbb Z)\) with \(L=2\pi\); write \(\theta_t=\arg W_t\), \(R_t=|W_t|\). For nonnegative even \(p\), define the weighted angular measure
\[
 \mu_p(A)=\int_0^1 R_t^p{\bf1}_{\{\theta_t\in A\}}\,dt .
\tag{1}
\]
Take \(R^0=1\). The values assigned to angles at zero are immaterial. Planar Brownian motion a.s. avoids zero at all \(t>0\): after each deterministic positive time this is the annulus hitting calculation with the harmonic function \(\log |x|\), sending the inner radius to zero and then the outer radius to infinity. Let \(U,V\) be the Brownian stochastic integrals of the radial and positively oriented tangential unit vectors against \(W\), respectively. They have unit quadratic variations and zero cross variation. The supremum of \(R\) on \([0,1]\) has all finite moments (by the usual one-dimensional reflection bound in each coordinate).

Let \(g\) be the continuous periodic function given by \(g(x)=x-x^2/L\) on \([0,L]\); its distributional second derivative is \(2\delta_0-2/L\). Denote its mollification by \(g_\epsilon=g*\rho_\epsilon\), where \(\rho_\epsilon\) is a periodic nonnegative smooth even approximate identity of integral one and support in angular distance \(\epsilon\). Derivatives and kernels use arclength, not normalized Haar measure. For fixed \(a\in\mathbb T\) apply Itô's formula to \(R_t^{p+2}g_\epsilon(\theta_t-a)\). Away from zero this is the ordinary smooth planar function in polar coordinates. Apply first after a positive deterministic time and send it to zero: the product's initial term tends to zero, its stochastic integrands are bounded by constants times \(R^{p+1}\), and its drift integrands by constants (for fixed \(\epsilon\)) times \(R^p\). Thus the limiting formula holds in \(L^2\), or for each term separately by Itô isometry and dominated convergence. The polar Laplacian of the product is \(R^p[(p+2)^2g_\epsilon+g_\epsilon'']\); the angular part of its stochastic differential is \(R^{p+1}g_\epsilon' dV\). Rearrangement gives
\[
\begin{split}
(\rho_\epsilon*\mu_p)(a)
={}&R_1^{p+2}g_\epsilon(\theta_1-a)+\frac{\mu_p(\mathbb T)}{L}\\
&-(p+2)\int_0^1 R_t^{p+1}g_\epsilon(\theta_t-a)\,dU_t
 -\frac{(p+2)^2}{2}\int_0^1 R_t^p g_\epsilon(\theta_t-a)\,dt\\
&-\int_0^1 R_t^{p+1}g_\epsilon'(\theta_t-a)\,dV_t.
\end{split}
\tag{2}
\]
For each deterministic \(a\), let \(F_p(a)\) be the right side with \(g,g'\) in place of their mollifications; define \(g'(0)\) arbitrarily. This is a well-defined random variable. Uniform Lipschitzness of \(g\) bounds its uniform mollification error by \(C\epsilon\). The derivative error is bounded, is \(O(\epsilon)\) outside the \(\epsilon\)-neighborhood of the jump, and each deterministic angle has zero time occupation almost surely. More quantitatively, at every positive deterministic time the angle is uniform and independent of \(R_t\) by rotation invariance. Itô isometry and the radial moment bounds give
\[
 {\mathbb E}\big|(\rho_\epsilon*\mu_p)(a)-F_p(a)\big|^2\le C_p\epsilon
\tag{3}
\]
(with a constant independent of \(a\)). Hence at every point in the countable dyadic angular grid, simultaneously for all nonnegative even \(p\), \(F_p(a)\) is the almost sure limit of the convolutions for \(\epsilon=2^{-n}\), by Chebyshev and Borel–Cantelli. It is therefore accessible from \(\mu_p\) by a Borel evaluation rule, assigning zero when the limit does not exist. There is no need to assume a continuous density version or to evaluate it at random mesh points.

\section{Mixed angular spatial quadratic variation}

Let \(A\) be a dyadic angular arc, including the full circle if desired. At mesh level \(n\) large enough, partition \(A\) into successive arcs \(I_i=[a_i,a_{i+1})\) of mesh \(L2^{-n}\) in a consistent unwrapped angular coordinate. Write \(\Delta_i=a_{i+1}-a_i\) and
\[
 M_i^p(s)=\int_0^s R_t^{p+1}{\bf1}_{\{\theta_t\in I_i\}}\,dV_t .
\]
Transporting the derivative's jump around the circle gives, away from arc endpoints,
\[
 g'(\theta-a_{i+1})-g'(\theta-a_i)
      =2\Delta_i/L-2{\bf1}_{\{\theta\in I_i\}} .
\]
The endpoints have zero time occupation. On the full circle the last grid point equals the first modulo $L$. The constant term $\mu_p(\mathbb T)/L$ cancels. Subtracting the formulas for \(F_p\) at the two ends in (2) therefore gives
\[
 F_p(a_{i+1})-F_p(a_i)=2M_i^p(1)+E_i^p,\qquad
 {\mathbb E}|E_i^p|^2\le C_p\Delta_i^2 .
\tag{4}
\]
Indeed all remaining kernel differences in (2) are Lipschitz in the angle, and the extra \(g'\) term is just its constant \(2\Delta_i/L\) times a single square-integrable martingale value. For both stochastic terms use Itô isometry. In particular \(\sum_i{\mathbb E}|E_i^p|^2\to0\), whereas \(\sum_i{\mathbb E}|M_i^p(1)|^2\) is bounded by \({\mathbb E}\int_0^1 R_t^{2p+2}dt\). By Cauchy–Schwarz, in the mixed sums of products of increments the errors in (4) can all be omitted in \(L^1\).

The main sums of products converge to their chronological brackets:
\[
 \sum_i M_i^p(1)M_i^q(1)
      \longrightarrow\mu_{p+q+2}(A)\quad\hbox{in }L^2 .
\tag{5}
\]
Here is the justification despite the random integrands. For each fixed \(p\) the brackets
\[
 H_i^p=\langle M_i^p\rangle_1
     =\int_0^1 R_t^{2p+2}{\bf1}_{\{\theta_t\in I_i\}}\,dt
\]
satisfy \(\sum_i{\mathbb E}(H_i^p)^2\to0\). Write the sum as a double time integral; its indicator can be nonzero only when the two angles are in the same cell. For any distinct positive deterministic times the probability of angle equality is zero, by conditioning on the earlier planar value and using the later nondegenerate Gaussian transition. Therefore the indicator tends to zero almost everywhere by Fubini; dominance follows from the finite moment of \(\sup R^{4p+4}\). By Burkholder–Davis–Gundy,
\[
 {\mathbb E}\max_i\sup_{s\le1}|M_i^p(s)|^4
 \le C\sum_i{\mathbb E}(H_i^p)^2\longrightarrow0 .
\]
Itô's product formula expresses the left minus the right of (5) as one terminal stochastic integral against \(V\), with integrand
\[
 \sum_i{\bf1}_{\{\theta_t\in I_i\}}
 \bigl(M_i^p(t)R_t^{q+1}+M_i^q(t)R_t^{p+1}\bigr).
\]
Indeed \(\sum_i\langle M_i^p,M_i^q\rangle_1=\mu_{p+q+2}(A)\). At a given time at most one summand is nonzero, so Itô isometry bounds the squared norm by twice the sum of terms of the form
\[
 {\mathbb E}\left[\max_i\sup_{s\le1}|M_i^p(s)|^2
                         \int_0^1 R_t^{2q+2}\,dt\right]\longrightarrow0
\]
by the fourth-moment estimate and Cauchy–Schwarz. This proves (5).

Combining (4)–(5) yields the extraction identity
\[
 \boxed{\displaystyle
 \sum_{I_i\subset A}
 [F_p(a_{i+1})-F_p(a_i)]
 [F_q(a_{i+1})-F_q(a_i)]
 \longrightarrow 4\,\mu_{p+q+2}(A)
 \quad\hbox{in probability}.}
\tag{6}
\]
We use mixed products because iterating squares of individual $F_p$ alone recovers only a lacunary list of powers.

\section{Reconstruction and measurability}

Start with \(\mu_0\). Equation (3) recovers its dyadic values \(F_0(a)\). Equation (6) with \(p=q=0\) recovers \(\mu_2\) at all dyadic arcs: the limit in probability has a deterministic subsequence converging almost surely, simultaneously for the countably many arcs by diagonal extraction. Use \((p,q)=(0,2n)\) successively to recover \(\mu_{2n+2}\) from \(\mu_0,\mu_{2n}\). For complete precision, select the deterministic subsequences using the Brownian law for every countable choice of powers and arcs; their resulting a.s. limits are measurable functions of the appropriate data. Dyadic half-open arcs and the total mass determine each finite Borel measure on the circle. Their evaluation map is Borel and injective on the standard Borel space of finite nonnegative circle measures, so its inverse on its image is Borel (and can be assigned a default elsewhere). This gives joint Borel recovery of all the even-weight measures.

Now let \(\Lambda\) be Brownian occupation in coordinates \((u,\theta)=(R^2,\arg W)\). Its support is contained in \([0,K]\times\mathbb T\) for some finite sample-dependent \(K\). For each dyadic arc \(A\) and every integer \(n\ge0\) the known number
\[
 \int u^n{\bf1}_{\{\theta\in A\}}\,d\Lambda(u,\theta)=\mu_{2n}(A)
\]
is its radial moment on that arc. These determine \(\Lambda\): any two compactly supported candidates can be put in one common compact radial interval, and polynomials approximate every continuous function of \(u\) there. Thus the radial measures on the dyadic arc restrictions agree, and hence the joint measures agree on a generating family of rectangles. The same countable-evaluation argument gives a Borel inverse on compactly supported candidates (a standard Borel subspace, as the union over integer radial bounds of the corresponding closed support subspaces). Pushing \(\Lambda\) forward by \((u,\theta)\mapsto\sqrt u(\cos\theta,\sin\theta)\) is the requested reconstruction of \(\mathcal O\).

The support of \(\mathcal O\) is exactly the path trace: every neighborhood of a path point is visited on a time interval of positive length by continuity, including at either endpoint, and points outside the compact trace have neighborhoods with zero occupation. Taking the support is measurable, since hitting an open set is equivalent to positive measure of that set.

For the last implication we use a trace decoder. Its complete proof is
the Lean theorem \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/KiwiLean/S0005/UniformEndpoint.lean}{\texttt{uniform\_endpoint}}
in~\cite{Archive}. The formalization notes outline the argument.
There is a fixed wedge such that almost surely arbitrarily small terminal
pieces lie in translates of it, each meeting the rest of the trace
only at its wedge vertex $z$ (see
\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/KiwiLean/S0005/ConeInitial.lean}{\texttt{ConeInitial}}). A path with this trace starting at zero
must enter each such piece. Ending outside it would require a return
from $z$ to $z$ inside the wedge.

The archived argument excludes these returns simultaneously. It splits
a proposed excursion across a gap with rational endpoints. Looking
backwards and forwards from the gap gives two wedge records. On each
side their horizontal levels form a null set and the vertical coordinates
are Lipschitz functions of these levels. The possible differences thus
form a planar null set, which the independent Gaussian increment across
the gap almost surely misses. Taking a countable union over gaps gives
endpoint uniqueness on a set of full measure. Restricting to countably
many compact sets of good paths of total probability one gives a Borel
decoder, since on each compact set the endpoint factors continuously
through the trace. Taking its argument recovers the terminal angle.

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean results cover Borel recovery of spatial occupation, the compact trace, the endpoint and the terminal direction. The maps work for every standard planar Brownian motion on $[0,1]$.
Lean uses high-frequency Fourier products and the trace decoder
described in Section~3. The Green-kernel proof of (2)--(6) is outside
this formalization.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/S0005-SCOPE.md}{formalization notes}
in the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/analysis-probability-and-optimization/s0005-brownian-angular-recovery/PROOF.md}{archived version}~\cite{Archive}
describe the formal results. The accompanying package contains 164 Lean source files.

\kiwideclarations{Archive}{the theorems}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}


\begin{references}
\bibitem{PPPY}
R.~Pemantle, Y.~Peres, J.~Pitman and M.~Yor, Where did the Brownian particle go?, \emph{Electron. J. Probab.} \textbf{6} (2001), paper 10. \doiref{10.1214/EJP.v6-83}. \arxivref{math/0404097}.

\bibitem{Perkins}
E.~Perkins, Local time is a semi-martingale, \emph{Z. Wahrscheinlichkeitstheorie verw. Gebiete} \textbf{60} (1982), 79--117. \doiref{10.1007/BF01957098}.

\bibitem{Liu}
Z.~Liu, The range of planar Brownian motion from angular occupation, Zenodo (2026). \doiref{10.5281/zenodo.25516382}.

\bibitem{Wang}
Z.~Wang, Reconstructing Brownian occupation from angular occupation and hidden diffusion occupation from scalar local times, Zenodo (2026). \doiref{10.5281/zenodo.25738422}.

\bibitem{First}
A.~V\'azquez Velasco, \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/6c1c305db99014d6653a02e88eee747dd4f234ee/research/major-open-problems-2026-12-16/probability/pemantle-peres-pitman-yor-planar-angular-occupation-recovery.md}{Original manuscript}, GitHub, 18 December 2026, revision \texttt{6c1c305db9}.

\bibitem{HP}
okbunnyrenard, Recovering a planar Brownian range from half-plane times, research draft, Zenodo (2026). \doiref{10.5281/zenodo.25506627}.

\bibitem{ZZ}
Y.~Zhao and Y.~Zhao, Angular occupation and level sets of planar Brownian motion, \arxivref{2611.17002v2} (2026).

\bibitem{KR}
H.~Kaspi and J.~Rosen, $p$-variation for families of local times on lines, \emph{Séminaire de Probabilités XXXIV}, Lecture Notes in Math. \textbf{1729} (2000), 171--184.

\bibitem{BY}
N.~Bouleau and M.~Yor, Sur la variation quadratique des temps locaux de certaines semi-martingales, \emph{C. R. Acad. Sci. Paris Sér. I} \textbf{292} (1981), 491--494.

\bibitem{BK}
R.~F.~Bass and D.~Khoshnevisan, Local times on curves and uniform invariance principles, \emph{Probab. Theory Related Fields} \textbf{92} (1992), 465--492. \doiref{10.1007/BF01274264}.

\bibitem{Archive}
A.~V\'azquez Velasco, \emph{kiwi-math-slopdrop},
version 3.0.0, Zenodo, 2026. \doiref{10.5281/zenodo.25792506}.
\end{references}
\end{document}